\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.12in,textheight=9.05in,centering,headheight=14pt,headsep=17pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{21,66,107}
\usepackage[unicode,colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\hypersetup{pdfauthor={Mingchang Liu},pdftitle={A diameter remainder in P\'olya's inequality for convex planar domains}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{citedtheorem}{Theorem}

\theoremstyle{remark}

\begin{document}
\title[A diameter remainder in P\'olya's inequality]{A diameter remainder in P\'olya's inequality for convex planar domains}
\author{Mingchang Liu}
\date{}
\begin{abstract}
For a bounded convex planar domain \(U\), let \(N_U(k^2)\) count
Dirichlet eigenvalues at most \(k^2\). We prove
\(k^2|U|-4\pi N_U(k^2)\ge c k\,\operatorname{diam}U\)
whenever \(N_U(k^2)>0\), with \(c>0\) universal.
A uniform bound also holds for simply connected domains with one
graph cap of fixed relative depth and uniformly integrable rescaled slopes.
For a fixed rectifiable Jordan domain, a supporting point with unit
arclength derivative or a suitable exposed corner gives a domain-dependent
bound.
\end{abstract}
\maketitle
\section{Introduction}

How far below the Weyl term must the Dirichlet counting function lie?
On a rectangle of fixed width, each transverse mode below the
test energy contributes a number of eigenvalues proportional to
the length, up to a rounding error. Comparison of the sum with
an integral leaves a deficit of the same order, even when the
width is only a few wavelengths. We prove such a bound for all convex planar
domains and show that, under a local geometric condition, control
of just one part of the boundary suffices.

Let \(U\) be a bounded planar domain, that is, a nonempty connected
open set. We count the eigenvalues of
the Dirichlet Laplacian with form domain \(H^1_0(U)\), including
ties and multiplicities. For \(k>0\) write
\[
 N_U(k^2)=\#\{j:\lambda_j(U)\le k^2\},\quad
 D=\operatorname{diam}U,\qquad
 \Delta_k(U)=k^2|U|-4\pi N_U(k^2).
\]
For a bounded open set we sum the counts and deficits of its
components, taking both quantities to be zero for the empty set.
In its non-strict form the Dirichlet conjecture of P\'olya \cite{Polya}
asks for \(\Delta_k(U)\ge0\). Tang and Wang \cite[Theorem~1.2]{TW}
proved strict positivity for every bounded simply connected planar
domain. Our concern is a lower bound uniform in the domain and in \(k\).

\begin{theorem}\label{thm:convex}
There is an absolute constant \(c>0\) such that for every bounded
convex planar domain \(U\) and every \(k>0\) with \(N_U(k^2)>0\),
\begin{equation}\label{eq:main}
               \Delta_k(U)\ge c kD .
\end{equation}
\end{theorem}

In particular the deficit is at least \(c\sqrt{k^2|U|}\), since
\(|U|\le D^2\). The diameter gives a stronger estimate on thin sets.
For convex sets it is comparable to perimeter, independently of
eccentricity. The order in \(k\) is sharp even on a square, by
comparison of the lattice count with the area of a quarter disk.
The proof gives no numerical value for \(c\).
The positive-count hypothesis is necessary. For small \(k\)
the deficit equals \(k^2|U|\).

\subsection{One exposed cap}
Simple connectivity alone cannot give a diameter bound, even at
positive count. Adjoin the rectangle \((0,L)\times(-L^{-2},L^{-2})\)
to the open unit disk. At the first eigenfrequency of the disk,
domain monotonicity gives a positive count on the union, while the
area stays bounded and the diameter tends to infinity.

We require a graph in a strip whose depth is a fixed fraction of
\(D=\operatorname{diam}U\). Fix \(0<\kappa<1\) and a function
\(\omega:[1,\infty)\to[0,\infty)\) tending to zero.
Suppose that after a rigid motion \(U\subset(0,D)\times(-D,0)\)
and that an absolutely continuous function
\(f:[0,D]\to[-\kappa D,0]\) satisfies
\begin{gather}
 f(0)=f(D)=-\kappa D,\quad \max f=0,\qquad
 \int_{\{|f'|>B\}} |f'|\,dx\le D\,\omega(B)\quad(B\ge1),
 \label{eq:tail}\\
 U\cap\{y>-\kappa D\}
   =\{(x,y): 0<x<D,\ -\kappa D<y<f(x)\}.
 \label{eq:cap}
\end{gather}
When all the conditions in this paragraph hold we say that \(U\)
has an exposed cap with data \((\kappa,\omega)\). The description applies
to the entire strip. It allows several components there (Figure~\ref{fig:cap}) and places
no condition on the length of the boundary below the strip.

\begin{theorem}\label{thm:cap}
If a bounded simply connected planar domain \(U\) has an exposed
cap with data \((\kappa,\omega)\) as above, then
\[
                \Delta_k(U)\ge c_{\kappa,\omega} kD
\]
whenever \(N_U(k^2)>0\), with \(c_{\kappa,\omega}>0\) independent
of \(U\) and \(k\). The estimate also holds without the count
condition for \(kD\) sufficiently large in terms of \(\kappa,\omega\).
\end{theorem}

A common Lipschitz bound suffices for \eqref{eq:tail}, as does a
uniform bound on \(D^{-1}\int_0^D |f'|^p\,dx\) for some \(p>1\).
For one fixed cap and all its dilations, absolute continuity suffices.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.82cm,y=.62cm,font=\small]
 \definecolor{capink}{RGB}{17,78,119}
 \definecolor{capfill}{RGB}{212,231,239}
 \def\wall{(.65,-2)--(1,-2.45)--(1.7,-3.5)--(2.9,-2.55)--(3,-4)
 --(4.3,-4.9)--(4.6,-3)--(5.5,-3.1)--(6,-4.6)--(6.7,-3.6)
 --(7.3,-5.1)--(7.7,-4.6)--(9,-6)--(8.6,-3.35)--(8,-2)}
 \def\leftcap{(.65,-2)--(.93,-.8)--(1,0)--(2.9,-.5)--(3.2,-1.15)
 --(3.6,-.91)--(4.5,-2)}
 \def\rightcap{(5.7,-2)--(6.8,-.7)--(7.1,-.93)--(7.36,-.65)--(8,-2)}
 \path[fill=black!5] \wall--cycle;
 \path[fill=capfill] \leftcap--cycle \rightcap--cycle;
 \draw[black!55,densely dashed] (0,0)--(10,0) (0,-2)--(10,-2);
 \draw[line width=.7pt,black!80] \wall;
 \draw[line width=1.1pt,capink] (0,-2)--\leftcap--\rightcap--(10,-2);
 \draw[<->,>=Latex] (10.25,0)--node[right] {\(\kappa D\)} (10.25,-2);
 \draw (0,-2.10)--(0,-1.90) node[below=4pt] {\(0\)};
 \draw (10,-2.10)--(10,-1.90) node[below=4pt] {\(D\)};
 \node[left] at (-.05,0) {\(y=0\)};
 \node[left] at (-.05,-2) {\(y=-\kappa D\)};
 \node[above,capink] at (2.1,.03) {\(f\)};
 \node at (3.7,-2.85) {\(U\)};
\end{tikzpicture}
\caption{Schematic of an exposed cap in \((0,D)\times(-D,0)\).
The thick curve is the graph of \(f\). The two shaded regions above
the lower dashed line form \(U\cap\{y>-\kappa D\}\). Where \(f=-\kappa D\),
the graph need not be part of the boundary.}
\label{fig:cap}
\end{figure}

\subsection{A single point of contact}
On a fixed rectifiable Jordan curve we can dispense with the graph
condition. A line supports the curve if it meets the curve and
the curve lies in one of the two closed half-planes it bounds.

\begin{theorem}\label{thm:contact}
Let \(U\) be the interior of a rectifiable Jordan curve with periodic
arclength parametrization \(\gamma\). Suppose that at \(\gamma(0)\)
one of the following conditions holds.
\begin{enumerate}
\item A supporting line passes through \(\gamma(0)\), and
\(\gamma'(0)\) exists with \(|\gamma'(0)|=1\).
\item In coordinates with \(\gamma(0)=0\), the whole curve satisfies
\(y\le -a|z|\) for some \(a>0\), where \(z=(x,y)\).
The one-sided derivatives \(\tau_\pm=\lim_{t\to0^\pm}\gamma(t)/t\) exist,
have norm one and satisfy \(\tau_-+\tau_+\ne0\).
\end{enumerate}
Then \(\Delta_k(U)\ge c_U k\) for every \(k\) with \(N_U(k^2)>0\),
where \(c_U>0\).
\end{theorem}

The supporting line in the first case may meet the curve elsewhere.
In the second case the derivatives point in the direction of travel,
so the last condition excludes a cusp with coincident departing rays.
Every regular \(C^1\) Jordan curve satisfies the first condition at a
highest point. Every simple polygon satisfies the second at a vertex
of its convex hull, whose two incident hull edges enclose the polygon
in a sector of angle less than \(\pi\).

\subsection{Comparison with earlier bounds}
Guo, Miao, Wang and Zhan \cite[Question~1.5]{GMWZ} ask for a
boundary-order improvement of the Dirichlet and Neumann estimates
above a positive frequency. Theorems~\ref{thm:convex}--\ref{thm:contact}
give the planar Dirichlet bound \(\Delta_k(U)\ge c_U k\) on these classes
for each fixed \(U\)
as soon as \(k\ge\sqrt{\lambda_1(U)}\). For varying convex domains,
large \(kD\) alone does not ensure a positive count. At \(k=1\) the
rectangles \((0,L)\times(0,1/L)\) have deficit one for \(L\ge1\).
The distinction
between a fixed domain and a varying family matters here. For a
fixed smooth simply connected domain, Tang and Wang
\cite[Remark~1.4]{TW} combine strictness with the high-frequency
estimates of Safarov and Filonov \cite{SF} to obtain a domain-dependent
bound. For convex domains, the upper estimate of Jiang and Lin
\cite[Corollary~1.6]{JL} includes a logarithmic error from the
enclosing rectangle that can outweigh the negative correction.
For triangles they already obtain \(\Delta_k(U)\ge kD/3\)
at positive count \cite[Corollary~1.12]{JL}. Indeed, their bound
at \(\lambda_j\) extends to \(j=N_U(k^2)>0\) since
\(t\mapsto |U|t-4\pi j/t\) is increasing.

For Dirichlet Riesz means of order \(3/2\), Geisinger, Laptev and
Weidl \cite[Sec.~5]{GLW} obtained a perimeter correction for planar
convex domains under a condition on their inner parallels.
Larson \cite[Theorem~1.1]{Larson} proved a boundary correction
for all bounded convex domains in dimension at least two and all
orders at least \(3/2\).
Frank and Larson \cite[Theorem~4.5]{FL} characterize the exponents
for which a uniform two-term bound holds for Dirichlet Riesz
means. In the plane Tang and Wang's inequality puts their critical
exponent at zero. The theorem on Riesz means requires a strictly
positive exponent. Their counting estimate
\cite[Theorem~5.2]{FL} bounds the absolute error, without a sign,
by \(C k|\partial U|(1+\log_+(kr_{\rm in}))\) in the plane,
where \(r_{\rm in}\) denotes the inradius. Their strict count gives our
convention by letting the energy decrease to \(k^2\) from above.

We use the boundary transport of Tang and Wang and Baur's
exact formula for a rectifiable Jordan domain (Theorem~\ref{thm:baur}).
The formula expresses the deficit as a sum of angles. We bound this
sum from below by comparing two paths with the same endpoints.
At bounded \(kD\) we use Tang and Wang's strict inequality
(Theorem~\ref{thm:tw}).
Blanchi \cite[Lemma~4 and (13)--(16)]{Blanchi} uses reflected
states and Fourier tests over repeated circuits for domains approaching
a long rectangle at high frequency. His stretching bound \cite[Theorem~1]{Blanchi}
starts with a fixed Lipschitz domain bounded by finitely many disjoint
Jordan curves made of finitely many regular \(C^1\) arcs. The domain
may have holes. The stretching threshold depends on the initial shape.
For convex domains of varying shape, Proposition~\ref{prop:thin}
gives sharp lower limits for \(\Delta_k(U)/(kD)\) in two thin regimes.
In the proof for general convex domains a cancellation on a single
tangent line gives a test at each of many separated points, even on
domains far from rectangles.

\subsection{How the geometry enters}
We work at frequency one by replacing \(U\) with \(kU\). Thus
\(R=kD\) is the diameter in the new coordinates and we write
\(\Delta(U)=|U|-4\pi N_U(1)\) for the rescaled domain.
The boundary transport acts on nonnegative Fourier modes. A function
localized in angle follows an explicit phase until its Fourier modes
approach zero. At a nearly straight boundary segment, the effect of
retaining only nonnegative modes can be computed by reflection.
On a convex domain, a positive proportion of one long arc yields
distinct tests of this kind. The other arc stays far enough away
to give a different final state. Thin domains require a separate
estimate by bracketing.

For an exposed cap the tangents may oscillate on arbitrarily short
scales. Instead of computing a reflection, we measure the change in
one component of the transport by integrating a positive rank-one
operator along the cap. The slope condition controls the contribution
of steep parts after summation over the test functions. An interior
approximation allows this argument even when the rest of the boundary
has infinite length.
For Theorem~\ref{thm:contact} we use reflection near a supporting
tangent and the rank-one identity near a corner. In both cases
we first choose a short arc on the original curve and then dilate.

\section{Comparing two boundary arcs}\label{sec:arcs}

Let \(P\) be the orthogonal projection in \(L^2(S^1,d\theta/(2\pi))\)
onto the closed span \(\mathcal H\) of \(e_j(\theta)=e^{ij\theta}\)
for \(j\ge0\). Let \(S\) be the backward shift on \(\mathcal H\), so
\(Se_0=0\) and \(Se_j=e_{j-1}\) for \(j\ge1\). For an absolutely
continuous path \(z=x+iy\) we use the unitary transport
\begin{equation}\label{eq:transport}
 Y'=\tfrac12(\bar z' S-z'S^*)Y,\qquad Y(0)=I .
\end{equation}
The generator is skew-adjoint with norm at most \(|z'|\), so the
integral equation has a unique norm-continuous solution by successive
approximation. Reparametrizing by arclength leaves the terminal
operator unchanged. Reversing the path takes its adjoint.

\begin{citedtheorem}[{Baur \cite[Theorem~1.1]{Baur}, at frequency one}]\label{thm:baur}
Let \(\gamma\) traverse the boundary of a rectifiable Jordan domain
\(U\) once in positive orientation at unit speed. Let \(V_\gamma\)
be the terminal transport for the generator
\(-i(z'S+\bar z'S^*)/2\) along \(\gamma\).
Then \(V_\gamma-I\) is trace class. If \(e^{i\theta_j}\ne1\)
are the eigenvalues of \(V_\gamma^*\), repeated with multiplicity
and with \(0<\theta_j<2\pi\), then
\[
                \Delta(U)=2\sum_j\theta_j .
\]
\end{citedtheorem}

The count includes eigenvalues at the threshold. A full turn contributes zero.
In particular the identity itself gives the non-strict Dirichlet
inequality on this class.

\begin{lemma}\label{lem:arcs}
Split the boundary of a rectifiable Jordan domain \(U\) into two
arcs and orient \emph{both} from the same point \(a\) to the same
point \(b\). If \(T_+,T_-\) are the terminal operators in
\eqref{eq:transport}, then
\begin{equation}\label{eq:arcs}
       \Delta(U)\ge\|T_+-T_-\|_{\mathrm{HS}}^2 .
\end{equation}
\end{lemma}

\begin{proof}
Take the positive circuit to follow the first arc and return along
the second, interchanging the labels if necessary. Its transport is
\(T_-^*T_+\). Conjugating Baur's generator by the antiunitary map
\(\sum c_j e_j\mapsto\sum i^j\bar c_j e_j\)
gives \eqref{eq:transport}. Thus \(T_-^*T_+\) has the same
eigenvalues as \(V_\gamma^*\), including multiplicities, and
differs from \(I\) by a trace-class operator.
Since \(4\sin^2(\theta/2)\le 2\theta\) for \(\theta\ge0\),
\(\|I-T_-^*T_+\|_{\mathrm{HS}}^2\le\Delta(U)\).
\end{proof}

We will test \eqref{eq:arcs} on families \((u_j)\) with Bessel bound
\(C\), meaning \(\sum_j|\langle v,u_j\rangle|^2\le C\|v\|^2\).
Expanding in an orthonormal basis and applying this bound to each
row gives
\begin{equation}\label{eq:bessel}
 \sum_j\|(T_+-T_-)u_j\|^2\le C\Delta(U).
\end{equation}
Thus a family of \(\asymp R\) inputs with a common Bessel bound
suffices if the outputs along the two arcs differ by a fixed
amount on average. Inner products are linear in the first entry.

\subsection{Free propagation}
Before compression to \(\mathcal H\), transport is multiplication by
a phase. For \(z=x+iy\) put
\[
 m_z(\theta)=\exp[-i(x\sin\theta+y\cos\theta)],
 \qquad p(\theta)=(\cos\theta,-\sin\theta).
\]
The angular derivative of its phase is \(-p(\theta)\cdot z\),
where the dot denotes the real Euclidean product.
For fixed \(h\in L^2(S^1)\) and \(z_0\in\mathbb C\), set
\(v(s)=P(m_{z(s)-z_0}h)\). Differentiating, we get the equation
\eqref{eq:transport} for \(v\) up to one term. Multiplication by
\(-i(x'\sin\theta+y'\cos\theta)\) sends only mode \(-1\) from the
discarded modes into \(\mathcal H\), with coefficient of modulus
\(|z'|/2\). Variation of constants therefore gives, for \(s<t\),
\begin{equation}\label{eq:propagation}
 \|Y(t)Y(s)^*v(s)-v(t)\|
 \le \tfrac12\int_s^t
  \big|\widehat{m_{z(r)-z_0}h}(-1)\big|\,|z'(r)|\,dr .
\end{equation}
Unitarity gives the same estimate backwards.

\begin{lemma}\label{lem:phase}
Let \(h\) be smooth, with all derivatives bounded uniformly in the
parameters under consideration. Suppose a smooth real phase \(\phi\)
satisfies \(\phi'\ge L\ge1\) and
\(|\phi^{(j)}|\le C_j L\) for \(j\ge2\) on the support of \(h\).
Then for every integer \(M\ge1\),
\[
 |\widehat{e^{i\phi}h}(n)|\le C'_M(L+|n|)^{-M}\quad(n\le0).
\]
The reversed signs give the analogous bound for \(n\ge0\).
Here \(e^{i\phi}\) is periodic, though \(\phi\) need only be defined
locally up to multiples of \(2\pi\).
\end{lemma}

\begin{proof}
Each integration by parts in the Fourier coefficient replaces the
amplitude \(a\) by \(-\partial_\theta(a/(i(\phi'-n)))\).
All derivatives of \((\phi'-n)^{-1}\) are \(O((L+|n|)^{-1})\)
on the support. Iterating \(M\) times proves the estimate.
\end{proof}

In particular the entire discarded tail has norm \(O_M(L^{-M})\),
by squaring and summing with one more integration by parts.

\subsection{Two identities for the compressed transport}
The rank-one commutator of the shifts also lets us measure the
effect of compression without following an individual mode.
Compare the use of this commutator for near rectangles in
Blanchi \cite[(13)--(16)]{Blanchi}. Set
\[
 X=(S+S^*)/2,\quad Z=-i(S-S^*)/2,\quad Ne_j=j e_j,\quad
 Q_s=Y(s)^* e_0 e_0^*Y(s).
\]
Here \(N\) is the nonnegative Fourier index operator, and \(X,Z\)
are the compressions of the horizontal and vertical components of \(p\).
Write \(X_s=Y(s)^*XY(s)\) and similarly for \(Z_s\).
The generator is \(iZx'-iXy'\), and \([X,Z]=i e_0e_0^*/2\).
Differentiating gives
\begin{equation}\label{eq:velocity}
 dX_s=-\tfrac12 Q_s\,dx,\qquad
 dZ_s=-\tfrac12 Q_s\,dy,\qquad
 d(Y^*NY)=-X_s\,dx-Z_s\,dy.
\end{equation}
For the last equality use \([N,S]=-S\) and \([N,S^*]=S^*\).
Both shifts are bounded in the graph norm of \(N\), so the integral
equation for \(Y\) preserves its domain. If the path starts at zero,
integration gives the following identity on the domain of \(N\),
\begin{equation}\label{eq:momentum}
 Y(s)^*NY(s)=N-x_sX-y_sZ+
 \tfrac12\int_0^s (z_s-z_t)\cdot dz_t\, Q_t .
\end{equation}
For the cap and the corner we choose inputs on which
\(N-x_sX-y_sZ\) has negative expectation at a boundary point.
Since \(Y(s)^*NY(s)\ge0\), the integral must compensate.

\section{Reflection on a convex boundary}\label{sec:convex}

We prove Theorem~\ref{thm:convex} at unit frequency. On a long convex
domain we shall send waves towards the upper boundary at many different
points. At each point a reflection on the tangent line gives an exact
solution of the transport equation. Convexity lets us follow this
solution away from the point of reflection and distinguish it from the
wave travelling along the lower boundary. If the two boundaries are too
close for this argument, we count transverse modes directly.
Throughout this section \(c\) and \(C\) denote positive absolute constants
whose values may change from line to line.

\subsection{The two graphs}
Take the ends of a diameter of \(\overline U\) to be \(a=(0,0)\) and
\(b=(R,0)\). Every point of \(\overline U\) lies within distance \(R\) of both
ends. Thus the vertical supporting lines at \(a,b\) meet \(\overline U\)
only at those points. From \(a\) to \(b\) the two boundary arcs are the
graphs of a concave function \(f\ge0\) and a convex function \(g\le0\),
both vanishing at the endpoints. They are continuous there by compactness
and uniqueness of the endpoint values, and hence absolutely continuous
on \([0,R]\) by convexity. Let \(T_+\) and \(T_-\) be the transports from
\(a\) to \(b\) on the graphs of \(f\) and \(g\), respectively. Write
\[
 H=\max_{[0,R]}(f-g),\qquad I=[R/4,3R/4],\qquad J=[R/3,2R/3].
\]
We have \(H\le R\). Comparison with the chords from the endpoints gives
\(|f'|,|g'|\le4\) almost everywhere on \(I\) and \(f-g\ge H/4\) there.
Also, the length of the boundary in any ball of radius \(r\) is at most
\(16r\). Indeed, splitting each graph at an extremum gives at most four
arcs on which both coordinates are monotone. On each arc the sum of
their variations between the first and last visits to the ball is at
most \(4r\).

Fix \(x_0\in J\) at which \(f\) is differentiable, and put
\(z_0=(x_0,f(x_0))\), \(\sigma=f'(x_0)\) and \(\alpha=\arctan\sigma\).
For \(z=(x,y)\) on either graph the supporting line gives
\begin{equation}\label{eq:convex-support}
 \rho=f(x_0)+\sigma(x-x_0)-y\ge0,\qquad |z-z_0|\le5|x-x_0|+\rho .
\end{equation}
Every point of the lower graph satisfies \(|z-z_0|\ge c_0 H\) with
an absolute \(c_0>0\). For \(x\in I\) its distance from the supporting
line is \(\rho/\sqrt{1+\sigma^2}\ge H/(4\sqrt{17})\), and outside \(I\)
we have \(|x-x_0|\ge R/12\).

\subsection{Incoming and reflected waves}
Let \(\phi_z\) denote the phase of \(m_{z-z_0}\). Its angular derivative is
\begin{equation}\label{eq:convex-phase}
 \phi_z'(\theta)=-(x-x_0)(\cos\theta-\sigma\sin\theta)-\rho\sin\theta .
\end{equation}
Choose a fixed smooth unit vector \(h\) in the circle \(L^2\) space,
supported where \(|\theta+\pi/2-\delta|<\delta/2\) modulo \(2\pi\).
Here \(\delta>0\) is small enough that \(\arctan 4+3\delta/2<\pi/2\).
We choose the factor in the outgoing amplitude to cancel mode
\(-1\) on the tangent line. Set
\[
 h_{\rm in}(\theta)=h(\theta+\alpha),\qquad
 h_{\rm out}(\theta)=e^{-2i(\theta+\alpha)}
                     h_{\rm in}(\pi-\theta-2\alpha).
\]
The supports are disjoint and \(-\sin\theta\) is bounded below by a
positive absolute constant on both. The factor
\(\cos\theta-\sigma\sin\theta=\sqrt{1+\sigma^2}\cos(\theta+\alpha)\)
is uniformly positive on the incoming support and uniformly negative
on the outgoing support.

It follows from \eqref{eq:convex-support} and \eqref{eq:convex-phase}
that \(\phi_z'\ge c|z-z_0|\) on the incoming support for \(x\le x_0\),
and on the outgoing support for \(x\ge x_0\). In either region,
with \(h_*\) the corresponding amplitude, Lemma~\ref{lem:phase} gives
\begin{equation}\label{eq:convex-tail}
 \|(1-P)m_{z-z_0}h_*\|\le C_q(1+|z-z_0|)^{-q}\qquad(q\ge1).
\end{equation}
Indeed, the higher phase derivatives are bounded by \(|z-z_0|\),
and the amplitudes have uniform derivative bounds. For
\(c|z-z_0|<1\) the norm bound by one suffices. For \(\phi_z'\le-c|z-z_0|\) the same estimate holds with \(P\)
in place of \(1-P\).

In particular, along any part of the relevant arc with \(|z-z_0|\ge r_0\ge1\),
the error in propagating \(P m_{z-z_0}h_*\) between its endpoints is at
most \(C r_0^{-2}\) in either direction. By \eqref{eq:propagation} it
suffices to integrate \eqref{eq:convex-tail} with \(q=3\).
The annulus \(2^jr_0\le |z-z_0|<2^{j+1}r_0\) contributes at most
\(C(2^jr_0)^{-2}\) by the length bound.

\subsection{One reflection}
Put \(\tau=(\cos\alpha,\sin\alpha)\). Along the tangent line \(z_0+s\tau\)
we have the exact solution
\begin{equation}\label{eq:convex-reflection}
 P m_{s\tau}(h_{\rm in}+h_{\rm out}).
\end{equation}
To check the transport equation, compute the coefficient at \(-1\)
before projection. The change of variable
\(\eta=\pi-\theta-2\alpha\) in the outgoing integral preserves
\(m_{s\tau}(\theta)=\exp(-is\sin(\theta+\alpha))\) and gives
\[
 e^{i\theta}e^{-2i(\theta+\alpha)}=-e^{i\eta}.
\]
The two integrals therefore cancel for every \(s\), so the residual in
\eqref{eq:propagation} vanishes. At \(s<0\) the outgoing phase derivative
is at most \(-c|s|\) on its support, and the same holds for the incoming
wave at \(s>0\). Thus \eqref{eq:convex-reflection} is within
\(C(1+|s|)^{-2}\) of the projected incoming wave on the left and of the
projected outgoing wave on the right.

Take \(B\ge1\) and \(R\ge12B\). Suppose that
\begin{equation}\label{eq:convex-good}
 |f'(x)-\sigma|\le\varepsilon\quad\text{for almost every }
 x\in[x_0-B,x_0+B].
\end{equation}
Our input and test vectors at the ends of the diameter are
\[
 u=P m_{a-z_0}h_{\rm in},\qquad v=P m_{b-z_0}h_{\rm out}.
\]
Both have norm at most one, and \(\|v\|\ge1-C R^{-2}\) by
\eqref{eq:convex-tail}. On the upper arc propagate \(u\) up to
\(x_0-B\) and \(v\) backwards to \(x_0+B\). In each case the result differs
from its projected wave by at most \(C B^{-2}\).

Across the middle interval compare the upper graph with the line
\(z_0+s\tau\), where \(s=(x-x_0)\sqrt{1+\sigma^2}\). Their heights at each
endpoint differ by at most \(B\varepsilon\), so the corresponding
multipliers differ in norm by at most \(B\varepsilon\). In the \(x\)
variable the difference of the two generators is the compression of
multiplication by \(-i(f'(x)-\sigma)\cos\theta\). Unitarity and variation
of constants bound the difference of the two transports by
\(2B\varepsilon\). Using \eqref{eq:convex-reflection} between the
endpoints and joining the three comparisons gives
\[
 \|T_+u-v\|\le C(B^{-2}+B\varepsilon).
\]

On the lower arc propagate \(u\) forwards and \(v\) backwards to
\(z=(x_0,g(x_0))\). For \(c_0H\ge1\) the errors are at most \(C H^{-2}\)
because the whole arc stays at distance at least \(c_0 H\) from \(z_0\).
At \(z\) the two unprojected waves are orthogonal by disjointness of
their supports, and their discarded parts have norm at most
\(C H^{-2}\) by \eqref{eq:convex-tail}. Unitarity gives
\(|\langle T_-u,v\rangle|\le C H^{-2}\). Consequently
\[
 \begin{aligned}
 \|(T_+-T_-)u\|
 &\ge \|v\|^2-\|T_+u-v\|-|\langle T_-u,v\rangle|\\
 &\ge 1-C(R^{-2}+B^{-2}+B\varepsilon+H^{-2}).
 \end{aligned}
\]
Fix \(B\) sufficiently large, then \(\varepsilon\) sufficiently small,
and finally \(H_0>12B\) sufficiently large. Since \(R\ge H\), for \(H\ge H_0\)
we have \(\|(T_+-T_-)u\|\ge 1/2\) at every point satisfying
\eqref{eq:convex-good}.

\subsection{Summing the reflections}
The nonincreasing slope of \(f\) has variation measure \(\mu\) of mass at
most \(8\) on the interior of \(I\). For \(R>12B\), Fubini's theorem gives
\[
 \int_J\mu([x-B,x+B])\,dx\le16B.
\]
Thus, apart from a set of length at most \(16B/\varepsilon\) and a null
set, every \(x_0\in J\) is a differentiability point satisfying
\eqref{eq:convex-good}. For all sufficiently large \(R\) a maximal
\(1\)-separated subset of these points has at least \(c R\) members, since
the intervals of radius one about them cover the set. Order them as
\(x_1<\cdots<x_m\) and denote the corresponding points on the graph by
\(z_j\) and the input vectors by \(u_j\).

These inputs satisfy a uniform Bessel inequality. Write
\(u_j=P\widetilde u_j\) with \(\widetilde u_j=m_{a-z_j}h_{{\rm in},j}\),
where \(h_{{\rm in},j}\) is the incoming amplitude at \(z_j\).
For \(x_j<x_l\) the multiplier in
\(\langle\widetilde u_l,\widetilde u_j\rangle\) is \(m_{z_j-z_l}\).
Its phase derivative is at least \(c|z_l-z_j|\) on the support of
\(h_{{\rm in},l}\), by \eqref{eq:convex-phase} with \(z_0=z_l\) and \(z=z_j\).
Lemma~\ref{lem:phase} at mode zero and the trivial bound for bounded
separations give a Gram entry of modulus at most
\(C(1+|x_l-x_j|)^{-2}\). By separation the absolute row sums
are uniformly bounded. The Schur test therefore gives a uniform
Bessel bound before projection, which passes to the \(u_j\) by
orthogonality of \(P\). Hence \eqref{eq:bessel} gives
\[
 cR\le m/4\le\sum_{j=1}^m\|(T_+-T_-)u_j\|^2 \le C\Delta(U).
\]
This proves the large-diameter estimate when \(H\ge H_0\).

\subsection{Bounded width}
Suppose \(H\le H_0\). Since \(N_U(1)>0\), the Dirichlet Poincar\'e
inequality on vertical sections gives \(H\ge\pi\). Partition \([0,R]\)
into intervals \(I_i\) of length \(L\), allowing a shorter final interval.
Above \(I_i\) use the enclosing rectangle of length \(\ell_i=|I_i|\)
and height
\[
 w_i=\max_{I_i} f-\min_{I_i} g\le 2H_0.
\]
Impose Dirichlet conditions along its horizontal edges and Neumann
conditions on the vertical sides. Restriction to the slabs and extension
by zero within each rectangle preserve the squared norm and the
Dirichlet integral after summation. This holds first for smooth
compactly supported functions on \(U\), then by density on \(H^1_0(U)\).
The min--max principle therefore bounds \(N_U(1)\) by the sum of the
mixed counts.

For a vertical mode \(j\ge1\) with \(\pi j\le w_i\), the horizontal indices
are the integers from \(0\) through
\(\lfloor(\ell_i/\pi)\sqrt{1-(\pi j/w_i)^2}\rfloor\). Hence
\begin{equation}\label{eq:convex-slabs}
 \pi N_U(1)\le \sum_i\bigl(\ell_i w_i/4-\ell_i d(w_i)+w_i\bigr),
\end{equation}
where
\[
 d(w)=w/4-\sum_{1\le j\le w/\pi}\sqrt{1-(\pi j/w)^2}.
\]
For \(w\ge\pi\) this is Weidl's \(f_{1/2}(w/\pi)\)
\cite[Sec.~2]{Weidl}. Blanchi \cite[(6)]{Blanchi} uses the same
profile also for \(w<\pi\), where \(d(w)=w/4\).
See also Liu and Zhang \cite[Lemma~3.2]{LZ}.
The sum in \(d(w)\) is strictly less than the integral of the same
decreasing function from \(0\) to \(w/\pi\), which is \(w/4\). Each new
summand enters at zero, so \(d\) is continuous and has a positive minimum
\(d_*\) on \([\pi/4,2H_0]\). The intervals meeting \(I\) have total length
at least \(R/2\) and satisfy \(w_i\ge H/4\ge\pi/4\).

The excess area of each rectangle is at most \(L\) times the sum of the
oscillations of \(f\) and \(g\) on its interval. Since each function has
total variation at most \(2H_0\), we have
\(\sum_i\ell_i w_i\le |U|+4LH_0\). Thus \eqref{eq:convex-slabs} gives
\[
 \pi N_U(1)\le |U|/4+LH_0-d_* R/2+2H_0(R/L+1).
\]
Fix \(L\) with \(2H_0/L\le d_*/4\) and then take \(R\) sufficiently large.
This proves \(\Delta(U)\ge cR\) also for bounded width.

We have obtained an absolute threshold \(R_0\) for both cases.
For \(R\le R_0\), Lemma~\ref{lem:bounded} gives
\(\Delta(U)\ge b(R_0)>0\), which is at least \(b(R_0)R/R_0\).
This proves Theorem~\ref{thm:convex} at all scales.

\section{Bounded diameters and distance to the boundary}\label{sec:compact}

For bounded diameters we need strictness on the possible limit domains.

\begin{citedtheorem}[{Tang and Wang \cite[Theorem~1.2]{TW}}]\label{thm:tw}
For every bounded simply connected planar domain \(U\) and every
\(k>0\), one has \(4\pi N_U(k^2)<k^2|U|\), including ties.
\end{citedtheorem}

No boundary regularity is required. Let
\(d_U(x)=\operatorname{dist}(x,U^c)\). On every bounded simply
connected planar domain we have the Hardy inequality
\begin{equation}\label{eq:hardy}
 \int_U \frac{|u|^2}{d_U^2}\le C_{\rm H}\int_U|\nabla u|^2
 \qquad (u\in H^1_0(U))
\end{equation}
with the same \(C_{\rm H}\). One may take \(C_{\rm H}=16\) by Ancona \cite{Hardy}.
Indeed let \(F:\mathbb D\to U\) be conformal. The Koebe quarter
theorem applied after a disk automorphism gives
\(4d_U(F(z))\ge (1-|z|^2)|F'(z)|\). For \(v\in C_c^\infty(\mathbb D)\),
expand the nonnegative integral
\[
 \int_{\mathbb D}\left|\nabla v+\frac{z}{1-|z|^2}v\right|^2
 =\int_{\mathbb D}|\nabla v|^2
 -\int_{\mathbb D}\frac{2-|z|^2}{(1-|z|^2)^2}|v|^2 ,
\]
identifying \(z\) with the radial vector. Taking \(v=u\circ F\)
and using conformal invariance of Dirichlet energy gives
\eqref{eq:hardy} by density.

We use compactness of complements, as in the planar domain
convergence theorem of \v Sver\'ak \cite{Sverak}. For the one-sided
spectral comparison needed here, \eqref{eq:hardy} gives a short
direct proof.

\begin{lemma}\label{lem:bounded}
For every \(R_0<\infty\) there exists \(b(R_0)>0\) such that
\(\Delta(U)\ge b(R_0)\) on every bounded simply connected planar
domain of diameter at most \(R_0\) with \(N_U(1)>0\).
\end{lemma}

\begin{proof}
Suppose \(\Delta(U_j)\to0\). Translate the domains into a fixed
open square \(Q\). Passing to a subsequence, we may suppose that
\(N_{U_j}(1)=n\ge1\) is constant, by comparison with \(Q\).
On the Riemann sphere the compact connected complements converge
along a further subsequence in Hausdorff distance to a connected
set \(F\supset Q^c\). Put \(U=F^c\). Every component of \(U\)
is simply connected. Indeed its complement is the union of \(F\)
and the other components, whose closures meet \(F\). Compact
subsets of \(U\) lie eventually in \(U_j\), so
\[
                 |U|\le\liminf |U_j|=4\pi n .
\]

Extend an orthonormal family of the first \(n\) eigenfunctions
of \(U_j\) by zero to \(Q\). Along one subsequence these converge
weakly in \(H^1_0(Q)\), strongly in \(L^2(Q)\) and almost everywhere
to an orthonormal family. To check its boundary condition, observe
that the Euclidean distances to the complements, truncated at one,
converge uniformly on \(Q\). Indeed only a fixed bounded neighborhood
of \(Q\) matters there. By \eqref{eq:hardy} and Fatou's lemma every
limit \(u\) vanishes almost everywhere on \(F\) and
\(\int_U |u|^2/d_U^2<\infty\). For the truncated distances one can
add \(\|u_j\|_2^2\) to the right hand side of \eqref{eq:hardy}.

Multiply \(u\) by a cutoff rising linearly from zero to one as \(d_U\)
runs from \(\epsilon\) to \(2\epsilon\). The squared norm of the term
where the gradient hits the cutoff is at most
\(4\int_{0<d_U<2\epsilon}|u|^2/d_U^2=o(1)\).
The other terms converge by dominated convergence, since
\(\nabla u=0\) almost everywhere on the zero set of \(u\).
Mollifying in the interior gives \(u\in H^1_0(U)\).

Weak lower semicontinuity for each linear combination of the
eigenfunctions gives \(N_U(1)\ge n\). The Dirichlet form on \(U\)
splits over its components. Only finitely many components can
contribute to the count since \(U\subset Q\). Summing
Theorem~\ref{thm:tw} over those components gives
\(4\pi n\le4\pi N_U(1)<|U|\), a contradiction.
\end{proof}

\section{A single exposed cap}\label{sec:cap}

We prove Theorem~\ref{thm:cap} for large \(R\). The boundary outside
the cap may have infinite length. We pass to a slightly dilated union of interior polygons with
polynomially bounded perimeter and deficit at most
\(\Delta(U)+o(1)\). A slight tilt then separates a piece of the cap from the
rest of its boundary in one projection. At the highest point in this projection, the free term
\(N-xX-yZ\) in \eqref{eq:momentum} has negative expectation on
our inputs. The left side is nonnegative. After summing over the
inputs we show that enough of the correction comes from horizontal
edges to force a decrease in \(X_s\) by \eqref{eq:velocity}.

\subsection{Inner approximation at a slightly higher energy}
Write \(d=\operatorname{dist}(\,\cdot\,,U^c)\) and let \(L\) be the
Dirichlet Laplacian on \(U\). Choose \(0<\sigma<1\) with
\(C_{\rm H}\sigma^2<1/2\), where \(C_{\rm H}\) is the constant in \eqref{eq:hardy}.
For every unit vector \(u\) in the spectral subspace of \(L\) for
\([0,1]\) we have
\begin{equation}\label{eq:cap-collar}
 \int_{\{d<a\}\cap U}\frac{|u|^2}{d^2}\le C a^{2\sigma}
 \qquad (0<a<1).
\end{equation}
This is a weaker form of the boundary decay estimate of
Davies~\cite[Theorem~4]{Davies}, which gives exponent \(2/c\)
for Hardy constant \(c^2\) with \(c\ge2\). We include the short argument for
\eqref{eq:cap-collar} to exhibit uniformity on the whole subspace.

Put \(w=\max(d,\epsilon)^{-\sigma}\), \(0<\epsilon<1\), and
\(D_\epsilon=\|wu/d\|_2\). The bounded Lipschitz multipliers \(w,w^2\)
preserve \(H^1_0(U)\). Since \(\|Lu\|_2\le1\) and
\(|\nabla w|\le\sigma w/d\), we obtain
\[
 \begin{aligned}
 D_\epsilon^2 &\le C_{\rm H}\|\nabla(wu)\|_2^2
 =C_{\rm H}\left(\operatorname{Re}\langle Lu,w^2u\rangle
           +\int_U|\nabla w|^2|u|^2\right)\\
 &\le C_{\rm H}(1+D_\epsilon+\sigma^2D_\epsilon^2).
 \end{aligned}
\]
Indeed \(wd\le1\) on \(d\le1\), and \(w\le1\) elsewhere.
Thus \(D_\epsilon\) stays bounded as \(\epsilon\downarrow0\), giving
\eqref{eq:cap-collar} by monotone convergence.

For a related cutoff on a spectral subspace see
Colbois, Girouard and Iversen \cite[Sec.~3.3, pp.~586--587]{CGI}.
Take \(\ell=R^{-p}\) with \(2p\sigma>2\), so that \(R^2\ell^{2\sigma}\to0\).
Let \(\chi\) be zero for \(d\le10\ell\), one for \(d\ge20\ell\)
and linear in \(d\) between these levels. Applying the same product
identity and \eqref{eq:cap-collar}, with
\(|\langle Lu,\chi^2u\rangle|\le\|Lu\|_2\|\chi^2u\|_2\le1\),
gives
\[
 \|\chi u\|_2^2\ge1-C\ell^{2+2\sigma},\qquad
 \|\nabla(\chi u)\|_2^2\le1+C\ell^{2\sigma}.
\]

Enlarge each open square of the mesh \(\ell\) by \(\ell/10\)
on each side and take the union of those enlarged squares whose
closures lie in \(U\). This union contains the compact set
\(\{d\ge10\ell\}\), as is seen by taking any original closed
mesh square containing a given point of the set. The boundary of
the union consists of disjoint simple rectilinear polygons.
Indeed left and right edges have distinct coordinates modulo \(\ell\),
as do bottom and top edges. At a vertex of the resulting subdivision,
occupancy of just two opposite quadrants would require coincident
left and right edge coordinates. This excludes a crossing or a
contact at a single point. The same separation of opposite edges
excludes any slit along an edge.

Let \(V\) be the union of the interiors of the outermost polygons.
The complement of \(U\) on the sphere is connected, contains infinity
and misses each polygon. Hence \(\overline V\subset U\).
The components of \(V\) have disjoint closures and total perimeter
\(O(R^2/\ell)\), by summing over \(O(R^2/\ell^2)\) squares.
Multiplication by \(\chi\) maps the spectral subspace injectively
into \(H^1_0(V)\) for large \(R\). By the min--max principle, for
\(\lambda=(1+C_0\ell^{2\sigma})^{1/2}\) with \(C_0\) sufficiently
large, we have
\[
 N_{\lambda V}(1)=N_V(\lambda^2)\ge N_U(1),\qquad
 |\lambda V|\le |U|+O(R^2\ell^{2\sigma}).
\]
Applying \eqref{eq:arcs} on each component gives, for any component
\(V_0\) of \(V\),
\begin{equation}\label{eq:cap-inner}
 \Delta(U)\ge\Delta(\lambda V)-o(1)
             \ge\Delta(\lambda V_0)-o(1).
\end{equation}

\subsection{Selecting the upper arc}
If the large-diameter bound fails for fixed \(\kappa,\omega\),
strict positivity gives a sequence with \(R\to\infty\) and
\(\Delta(U)=o(R)\). It suffices to contradict this along a subsequence.
By \eqref{eq:tail} the rescaled functions
\(F(t)=f(Rt)/R\) satisfy
\[
 |F(t)-F(t')|\le B|t-t'|+\omega(B) \qquad (B\ge1).
\]
They are equicontinuous, so we may suppose they converge uniformly
on \([0,1]\) to \(F_*\). Choose \(|\tau|<\kappa/16\) so that
\(F_*(t)+\tau t\) has a unique maximum at \(t_*\).
Indeed the maximum as a function of \(\tau\) is convex and every
maximizer is a subgradient. Take a point of differentiability.
Since \(\max F_*=0\), we have \(F_*(t_*)\ge-|\tau|\) and
\(0<t_*<1\).

Choose a closed interval \(I\subset(0,1)\) centered at \(t_*\),
of positive length, with \(F_*>-\kappa/4\) on a neighborhood of \(I\).
Let \(I'\) be its concentric half and set
\(p_0=(\tau,1)/\sqrt{1+\tau^2}\).
In \(R^{-1}\overline U\), the \(p_0\)-projection outside
\(I'\times(-\kappa/2,\infty)\) stays a fixed amount below
\(p_0\cdot(t_*,F_*(t_*))\) for large \(R\).
For abscissae outside \(I'\) this follows by uniqueness and uniform
convergence, since heights are bounded by \(F\). For heights at most
\(-\kappa/2\) it follows from the bound on \(|\tau|\).

Over \(RI\) the upper boundary of \(V\) is a staircase.
In fact, for each enlarged column meeting \(RI\), the highest
retained top edge is at the largest grid top level strictly below
the minimum of \(f\) on the closed enlarged base. All squares
below it down through height \(-\kappa R/2\) are retained.
These assertions follow from \eqref{eq:cap}, since the bases
lie in the chosen neighborhood after division by \(R\).
The tops therefore differ from \(f\) by \(o(R)\) uniformly, by
equicontinuity and rounding. Taking the highest available top between
successive column edges and inserting the vertical steps gives the
staircase. Filling holes leaves it unchanged, since points above the
tops escape vertically. The common strip around \(-\kappa R/2\)
puts this whole arc on a single component \(V_0\).

Trim at most \(2\ell\) at each end in the horizontal direction to
place both endpoints inside horizontal edges. Dilate by \(\lambda\)
and translate the left endpoint to the origin. Denote the staircase
and the complementary arc of \(\partial(\lambda V_0)\), both directed
from the left endpoint to the right, by \(\Gamma_+\) and \(\Gamma_-\).
Before scaling, the complementary arc over \(RI'\) was below
\(-\kappa R/2\) by the filled columns. The staircase approximates
the height at \(Rt_*\) within \(o(R)\). Thus there is a constant
\(\delta>0\), fixed on the subsequence, such that
\begin{equation}\label{eq:cap-gap}
 M=\max_{\Gamma_+}p_0\cdot z,\qquad
 \max_{\Gamma_-}p_0\cdot z\le M-\delta R .
\end{equation}
Since \(\operatorname{diam}(\lambda V_0)\le\lambda R\le 2R\),
both arcs lie in \(|z|\le2R\), and \(M\ge\delta R\) since
\(0\in\Gamma_-\).

\subsection{A family of incident waves}
Let \(z_*=(x_*,y_*)\in\Gamma_+\) realize the maximum in
\eqref{eq:cap-gap}. Take a smooth \(L^2\)-unit vector \(h\) supported
where \(|p(\theta)-p_0|<\delta/20\). Set
\[
 v_j=e^{ij\theta}h,\qquad u_j=Pv_j,\qquad
 J=\mathbb Z\cap[M-2\delta R/3,M-\delta R/3].
\]
The band of admissible levels is shown in Figure~\ref{fig:gap}.
We have \(|J|\asymp R\). The \(u_j\) have Bessel bound
\(\|h\|_\infty^2\) by orthogonality before multiplication by \(h\)
and projection.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.78,font=\small,line join=round]
 \definecolor{capink}{RGB}{17,78,119}
 \fill[capink!15] (-.6,2.064)--(8.6,1.696)--(8.6,2.246)--(-.6,2.614)--cycle;
 \draw[black!75] (-.6,3.164)--(8.6,2.796);
 \draw[black!75,densely dashed] (-.6,1.514)--(8.6,1.146);
 \draw[thick] (0,0) --(-.38,0) |- (.55,-1.2) |- (1.6,-.7) |- (2.9,-1.95)
 |- (3.7,-1.5) |- (5,-2.05) |- (6.5,-1.5) |- (7,-.9) |- (8.35,-1.15)
 |- (8,0);
 \draw[very thick,capink] (0,0) -| (.5,1.1) -| (1,1.8) -| (1.5,2.3)
   -| (2,2.6) -| (2.5,2.75) -| (3,3) -| (3.5,2.7) -| (4,2.5) -| (4.5,2.4)
   -| (5,2) -| (5.5,1.6) -| (6,1.3) -| (6.5,1) -| (7,.6) -| (7.5,0) -- (8,0);
 \draw[-{Latex[length=2mm]},thick] (3.5,3)--++(.04,1) node[above] {\(p_0\)};
 \fill (3.5,3) circle (1.6pt) node[above left] {\(z_*\)};
 \fill (0,0) circle (1.4pt) node[above left] {\(0\)};
 \fill (8,0) circle (1.4pt) node[above right] {\(z_{\rm end}\)};
 \node[capink] at (.68,2.79) {\(\Gamma_+\)};
 \node at (4,-2.44) {\(\Gamma_-\)};
 \node[right] at (8.6,2.796) {\(p_0\cdot z=M\)};
 \node[right] at (8.6,1.971) {\(j\in J\)};
 \node[right] at (8.6,1.146) {\(p_0\cdot z=M-\delta R\)};
\end{tikzpicture}
\caption{Schematic of the projection gap in \eqref{eq:cap-gap}. The band
\(M-2\delta R/3\le p_0\cdot z\le M-\delta R/3\) gives the levels \(j\in J\).
The staircase
reaches the upper line at \(z_*\). The entire complementary path
lies below the dashed line.}
\label{fig:gap}
\end{figure}

On \(\Gamma_-\) the phase derivative of \(m_z e^{ij\theta}\)
on this support satisfies \(j-p(\theta)\cdot z\ge\delta R/5\).
The higher derivatives of the phase are \(O(R)\), so by
Lemma~\ref{lem:phase} the negative Fourier coefficients of \(m_z v_j\)
are \(O_q((R+|n|)^{-q})\) at indices \(n<0\), for every \(q\).
In particular \eqref{eq:propagation} with input \(v_j\) and
the polynomial length bound for \(\Gamma_-\) give
\[
 T_-u_j=P m_{z_{\mathrm{end}}}v_j+o(1)
\]
uniformly in \(j\), where \(z_{\mathrm{end}}\) is the common endpoint.
The omitted tails at the start and finish have norm \(o(1)\).
Since \(X\) compresses multiplication by \(\cos\theta\), which
commutes with \(m_{z_{\mathrm{end}}}\), we obtain
\begin{equation}\label{eq:cap-lower}
 \langle (X-T_-^*XT_-)u_j,u_j\rangle=o(1).
\end{equation}

At \(z_*\) the reverse inequality \(j-p(\theta)\cdot z_*
\le-\delta R/5\) holds. Here we use only the initial vectors.
Since \(j\ge\delta R/3\), smoothness of \(h\) gives decay to
every order in \(R\) for the negative tail of \(v_j\), even
in \(H^1\). Hence \(\langle Nu_j,u_j\rangle=j+O_h(1)\), and
the compression formulas for \(X,Z\) give
\[
 \begin{aligned}
 \langle (N-x_*X-y_*Z)u_j,u_j\rangle
 &=\int (j-p(\theta)\cdot z_*)|h(\theta)|^2\,\frac{d\theta}{2\pi}
       +O_h(1)\\
 &\le-\delta R/6 .
 \end{aligned}
\]
In \eqref{eq:momentum} at \(z_*\) the left side is nonnegative.
The integral correction must therefore contribute at least
\(\delta R/6\) on each \(u_j\). The displacements in that integral
have norm at most \(2R\), and \(dx\ge0\) along \(\Gamma_+\).
Taking absolute values and extending to the entire arc, then summing
over \(J\), gives
\begin{equation}\label{eq:cap-mass}
 c_1R\le\int_{\Gamma_+}b\,dx+\int_{\Gamma_+}b\,|dy|,
 \qquad b(s)=\sum_{j\in J}\langle Q_su_j,u_j\rangle .
\end{equation}
By \eqref{eq:velocity} only the first integral measures the decrease
in \(X_s\). We must show that the vertical steps cannot account for
all the mass.
The rank-one formula for \(Q_s\) and the Bessel bound give
\[
 b(s)=\sum_{j\in J}|\langle Y(s)^*e_0,u_j\rangle|^2
 \le\|h\|_\infty^2 .
\]
Applying the same bound to \((Y(s)^*-Y(t)^*)e_0\) shows that
\(\sqrt b\), hence also \(b\), is Lipschitz in arclength with
constant \(O_h(1)\), by \eqref{eq:transport}.

\subsection{From vertical steps to horizontal velocity}
For a vertical step let \(a_i\) be its absolute height and \(x_i\)
its abscissa, both measured before dilation and translation.
The two column bases giving the neighboring levels lie in
\(J_i=[x_i-3\ell,x_i+3\ell]\). Thus
\[
 a_i\le 2\ell+\int_{J_i}|f'|.
\]
The distinct column edges have spacing at least \(\ell/5\), so
these intervals have bounded overlap. Fix \(B\ge1\). If
\(a_i>16B\ell\), the contribution from \(|f'|\le B\) together
with the rounding error is at most \(8B\ell<a_i/2\). Hence
\[
 \sum_{a_i>16B\ell}a_i
 \le 2\sum_i\int_{J_i\cap\{|f'|>B\}}|f'|
 \le C R\,\omega(B).
\]
After dilation these steps contribute at most \(C_hR\,\omega(B)\)
to the last integral in \eqref{eq:cap-mass}. Now choose \(B\)
so large that this is at most \(c_1R/4\). In particular the
choice follows the selection of the gap \(\delta\) and of \(h\).

Each remaining step has length \(O_B(\ell)\). Pair it with the
last \(\ell/6\) of the preceding horizontal edge, omitting the
first step if necessary at cost \(O_{B,h}(\ell)\).
These horizontal segments are disjoint. On each pair the oscillation
of \(b\) is \(O_{B,h}(\ell)\), so the vertical integral is at most
\(C_B\) times the horizontal one plus \(O_{B,h}(\ell^2)\).
There are \(O(R/\ell)\) steps. Consequently the total error
is \(O_{B,h}(R\ell)=o(R)\), and \eqref{eq:cap-mass} yields
\[
 \int_{\Gamma_+} b\,dx\ge c_2R .
\]

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:cap}]
By \eqref{eq:velocity} the last integral equals
\(2\sum_{j\in J}\langle (X-T_+^*XT_+)u_j,u_j\rangle\).
Subtracting the sum in \eqref{eq:cap-lower} costs \(o(R)\).
Since \(X\) is a contraction, \(\|u_j\|\le1\) and both transports
are unitary, Cauchy--Schwarz and \eqref{eq:bessel} give
\[
 c_3 R\le \sum_{j\in J}\|(T_+-T_-)u_j\|
 \le |J|^{1/2}\|h\|_\infty\Delta(\lambda V_0)^{1/2}.
\]
Thus \(\Delta(\lambda V_0)\ge c_4R\),
contradicting \eqref{eq:cap-inner} and \(\Delta(U)=o(R)\).
This proves the bound above a threshold \(R_0(\kappa,\omega)\).
For \(R\le R_0\) and positive count, Lemma~\ref{lem:bounded}
gives \(\Delta(U)\ge b(R_0)R/R_0\). Scaling back proves the theorem.
\end{proof}

\section{A single point on a rectifiable boundary}\label{sec:contact}

We prove Theorem~\ref{thm:contact}. Keep the arclength parameter \(t\)
on the original curve, of length \(L\). We compare the two arcs of
\(k\gamma\) from \(k\gamma(-r_0)\) to \(k\gamma(r_0)\), with
\(0<r_0<L/2\) fixed before \(k\to\infty\). Write \(T_+\) for
transport through the contact and \(T_-\) for transport on the
complementary arc. It suffices to prove the estimate for \(k\ge k_0(U)\).
For \(0<k\le k_0\) with positive count, Lemma~\ref{lem:bounded}
applied to \(kU\) gives
\(\Delta_k(U)\ge b(k_0D)\ge b(k_0D)k/k_0\).

\subsection{A supporting tangent}
Place the contact at zero and the curve in \(y\le0\).
The derivative at the contact is horizontal. Choose the orientation
so that \(\gamma'(0)=\xi=(1,0)\). We will reflect at a family of
nearby centers, using the same horizontal comparison at every center.

\smallskip
\noindent\emph{Ordering the contacts.}
Starting from zero, all other contacts with the positive horizontal
ray precede all contacts with the negative ray. Indeed, suppose a
left contact precedes a right one. Take the arc from zero to that left
contact and the disjoint arc from the right contact to \(\gamma(-s)\)
for small \(s>0\). Extend the latter vertically to the support line.
This extension misses the first arc. Near zero the first arc has
positive abscissa, whereas the abscissa of \(\gamma(-s)\) lies
strictly between the left contact's abscissa and zero.
The rest of the first arc stays away from zero. If the second arc
meets the vertical segment earlier, follow it only up to the first
such meeting and then go vertically to the line. This gives
disjoint paths joining alternating points on the boundary of a
half-plane, which is impossible by the Jordan curve theorem.
Indeed the two compact paths have positive separation, so we can
approximate them by disjoint polygonal arcs
with the same endpoints and interiors in the open half-plane, erasing
loops, and close the first arc by its boundary segment.

Choose \(c=\gamma(t_c)\) with parameter strictly between the last
right contact and the first left contact. Thus \(c\) lies below
the line. In the parameter interval \([0,L]\) use
\(0\) or \(L\) for a missing endpoint. These extrema exist by
compactness and the signs of the abscissa near \(0\) and \(L\).
For sufficiently small fixed \(\delta>0\) put
\[
 p_-=(\sin\delta,\cos\delta),\qquad
 p_+=(-\sin\delta,\cos\delta).
\]
For some \(\eta>0\) we have
\begin{equation}\label{eq:contact-directions}
 p\cdot z\le-\eta|z|
\end{equation}
on the oriented arc from \(c\) to zero for \(p\) near \(p_-\),
and from zero to \(c\) for \(p\) near \(p_+\).
Near zero this follows from \(y\le0\) and
\(\gamma(t)=t\xi+o(|t|)\). Away from zero the abscissa has the
required strict sign at every remaining contact. The sign persists
in neighborhoods of these contacts, and on the remaining compact
set \(y\) is strictly negative. This proves the claim by first
choosing \(\delta\), then shrinking the two angular neighborhoods.

\smallskip
\noindent\emph{Nearby centers.}
Fix \(r_0\) so small that \(c\) lies on the complementary arc
and \(|\gamma(t)|\ge |t|/2\) for \(|t|\le r_0\).
Take \(0<b<\eta/8\), with \(\eta\le1\), and \(|u|\le br\).
For sufficiently small \(r>0\), on \(r\le |t|\le r_0\) and on
the complementary arc,
\eqref{eq:contact-directions} still holds with \(z\) replaced
by \(z-\gamma(u)\) and \(\eta\) by \(\eta/2\).
Indeed the complementary arc stays away from zero, so on both
parts \(|z|\ge r/2\) and \(|\gamma(u)|\le br\le2b|z|\).

The unit derivative at zero gives
\[
 \int_{-r}^r|\gamma'(t)-\xi|^2\,dt
 =4r-2\xi\cdot(\gamma(r)-\gamma(-r))=o(r).
\]
Fix a small \(\epsilon>0\). For sufficiently small \(r\) a set
\(E\subset[-br,br]\) of length at least \(br\) satisfies
\begin{equation}\label{eq:mean-tangent}
 \int_I |\gamma'-\xi|\le \epsilon |I|
 \quad\text{for every interval }I\subset[-r,r]\text{ meeting }E .
\end{equation}
Indeed the total integral is \(o(r)\) by Cauchy--Schwarz.
The weak maximal inequality bounds the length covered by intervals
of larger average by \(o(r)/\epsilon\). To see this directly, from
any finite family of such intervals select successively a longest
remaining interval and discard all that meet it. The triples of the
selected intervals cover the family. Summing and using open intervals
with rational endpoints gives the assertion up to a null set.

In particular
\(|\gamma(t)-\gamma(u)-(t-u)\xi|\le\epsilon |t-u|\)
for \(u\in E\) and \(|t|\le r\).
Thus, for all sufficiently small \(\epsilon\), some \(d>0\)
independent of \(\epsilon,r\) satisfies
\begin{equation}\label{eq:contact-phase}
 -p\cdot(\gamma(t)-\gamma(u))\ge d|t-u|
 \qquad (|t|\le r_0)
\end{equation}
for \(p\) near \(p_-\) if \(t<u\) and near \(p_+\) if \(t>u\).
For \(|t|\ge r\) we used the displaced version of
\eqref{eq:contact-directions} and \(|\gamma(t)|\ge |t|/2\).

\smallskip
\noindent\emph{Reflection.}
Use the amplitudes of Section~\ref{sec:convex} with \(\alpha=0\)
and \(h\) supported in a sufficiently small interval about
\(-\pi/2+\delta\). The incoming and outgoing supports then give
directions near \(p_-\) and \(p_+\), respectively. For \(u\in E\)
put \(z_u=k\gamma(u)\) and
\[
  f_u=P m_{k\gamma(-r_0)-z_u}h_{\rm in},\qquad
  g_u=P m_{k\gamma(r_0)-z_u}h_{\rm out}.
\]
The norms tend to one uniformly by Lemma~\ref{lem:phase}.
On the complementary arc propagate \(f_u\) forward and \(g_u\)
backward to \(kc\). On each part the phase derivative is bounded
below by a fixed multiple of \(k\) by \eqref{eq:contact-directions}
with displaced center. The propagation errors are \(O(k^{-2})\)
by \eqref{eq:propagation} since the scaled length is at most \(kL\).
The two free waves there have disjoint angular supports and negligible
discarded tails. Thus \(\langle T_- f_u,g_u\rangle=o(1)\) uniformly.

On the test arc outside \(|t-u|\le B/k\) the errors are \(O(B^{-2})\)
by \eqref{eq:contact-phase} and integration of
\(C(1+k|t-u|)^{-3}k\,dt\). On the middle interval compare the curve
with the horizontal line \(z_u+k(t-u)\xi\).
The integrated norm of the generator difference and the sum of
the endpoint displacements are each bounded by
\[
 k\int_{u-B/k}^{u+B/k}|\gamma'(t)-\xi|\,dt\le 2B\epsilon
\]
by \eqref{eq:mean-tangent} for \(k\) large.
Unitarity and \eqref{eq:convex-reflection} give
\(\|T_+ f_u-g_u\|\le C(B^{-2}+B\epsilon)\).
Here \(C\) may depend on the angular support, the amplitude and \(d\).
Fix \(\delta,\eta,r_0,b\), then \(d\) and \(h\), before choosing
\(B\) large. Next take \(\epsilon\) small compared with
\(\sin\delta\) and \(1/B\), and finally choose \(r\) as above.
For all sufficiently large \(k\) we obtain
\(\|(T_+-T_-)f_u\|\ge1/2\) throughout \(E\).

Choose a maximal \(1/k\)-separated family in \(E\).
It has at least \(brk/2\) members. For \(u<v\), the phase of
\(m_{z_u-z_v}\) has derivative at least \(dk(v-u)\) on the
incoming support by \eqref{eq:contact-phase} centered at \(v\).
Lemma~\ref{lem:phase} therefore bounds the absolute Gram entries
before projection by \(C(1+k|v-u|)^{-2}\).
As in Section~\ref{sec:convex}, the row sums are bounded independently
of \(k\), giving a common Bessel bound after projection.
Now \eqref{eq:bessel} yields \(\Delta_k(U)\ge c_U k\).

\subsection{An exposed corner}
Here we use the change of velocity along the short arc. Write
\(e=(\tau_-+\tau_+)/|\tau_-+\tau_+|\) and
\(m=e\cdot\tau_-=e\cdot\tau_+>0\). Then
\begin{equation}\label{eq:corner-dir}
 \int_{-r_0}^{r_0}|e\cdot\gamma'(t)-m|\,dt=o(r_0).
\end{equation}
Indeed on each side the mean square distance of \(\gamma'\)
from the corresponding one-sided tangent tends to zero, by the
same expansion as for a supporting tangent.
On the complementary arc \(|\gamma(t)|\ge r_0/2\) for all small \(r_0\),
by the one-sided derivatives near zero and compactness elsewhere.

Put \(\rho=kr_0\), \(z_0=k\gamma(-r_0)\) and \(p_0=(0,1)\).
Choose a smooth unit vector \(h\) supported where
\(|p(\theta)-p_0|\le a/16\), independently of \(r_0\).
For \(M=-p_0\cdot z_0\ge a\rho/2\) take
\[
 u_j=P(e_j h),\qquad
 j\in J=\mathbb Z\cap[M-a\rho/4,M-a\rho/8].
\]
The Bessel bound is \(\|h\|_\infty^2\) and \(j\ge a\rho/4\).
Translate both paths by \(-z_0\), so that a point \(z\) of
\(k\gamma\) has displacement \(w=z-z_0\). On the complementary arc,
for \(p=p(\theta)\) on the support of \(h\),
\[
 j-p\cdot w=(j-M)+(p-p_0)\cdot z_0-p\cdot z
 \ge -a\rho/4-a\rho/16+15a\rho/32=5a\rho/32 .
\]
At the vertex \(w_*=-z_0\) the same expression is at most
\(-a\rho/16\).

Let \(X_e=e_x X+e_y Z\). For fixed \(r_0\) the complementary arc
has length \(O_{r_0}(\rho)\) and all higher phase derivatives are
\(O_{r_0}(\rho)\). As in \eqref{eq:cap-lower}, free propagation along
that arc gives
\[
 \langle (X_e-T_-^*X_eT_-)u_j,u_j\rangle=o(1)
\]
uniformly in \(j\). In contrast, at the vertex the uncorrected
expectation in \eqref{eq:momentum} is
\[
 \langle (N-w_*\cdot(X,Z))u_j,u_j\rangle
 =\int(j-p\cdot w_*)|h|^2\,\frac{d\theta}{2\pi}+O_h(1)
 \le -a\rho/20
\]
for large \(k\), since the negative Fourier tail of \(e_jh\)
decays rapidly in \(H^1\).
Positivity of \(N\) forces the integral term to compensate.
The distance to the vertex on the incoming part is at most \(\rho\).
Since \(|J|\ge a\rho/8-1\), writing \(s\) for scaled arclength on the test arc and
\(b(s)=\sum_{j\in J}\langle Q_s u_j,u_j\rangle\), we obtain
\[
 \int_0^{2\rho} b(s)\,ds\ge (a/10)|J|\ge a^2\rho/160,
 \qquad 0\le b(s)\le\|h\|_\infty^2 .
\]
These constants are independent of \(r_0\). By \eqref{eq:corner-dir},
\[
 \int b(s)\,e\cdot dw
 \ge m a^2\rho/160-\|h\|_\infty^2 k\,o(r_0)
 \ge m a^2\rho/320
\]
once \(r_0\) is chosen sufficiently small and then \(k\) sufficiently
large. By \eqref{eq:velocity} the integral is
\(2\sum_{j\in J}\langle(X_e-T_+^*X_eT_+)u_j,u_j\rangle\).
Subtracting the comparison on the other arc costs \(o(\rho)\).
Since \(\|X_e\|\le1\), Cauchy--Schwarz and \eqref{eq:bessel} give
\[
 c\rho\le 4\sum_{j\in J}\|(T_+-T_-)u_j\|
 \le 4|J|^{1/2}\|h\|_\infty\Delta_k(U)^{1/2}.
\]
This gives the asserted bound since \(|J|=O(\rho)\) and \(r_0\)
is fixed. \hfill\(\square\)

\section{Applications and sharp constants}
\subsection{Radial domains and deletion}\label{sec:examples}

\begin{corollary}\label{cor:radial}
Let \(r>0\) be an absolutely continuous function on the circle with
\(\|r'\|_\infty\le B\max r\), and set
\(U=\{s e^{i\theta}:0\le s<r(\theta)\}\).
If \(N_U(k^2)>0\), then \(\Delta_k(U)\ge c_B kD\).
Here \(c_B>0\) depends only on \(B\). No lower bound on
\(\min r/\max r\) is required.
\end{corollary}

\begin{proof}
Write \(T=\max r\), so \(T\le D\le 2T\), and place a maximum
at angle zero. Parametrize the boundary by
\[
             x=r(\theta)\sin\theta,\qquad y=r(\theta)\cos\theta-T.
\]
For some \(0<\delta<\pi/2\) depending only on \(B\),
\(x'\ge T/2\) almost everywhere on \([-\delta,\delta]\).
Indeed \(r\ge T(1-B\delta)\) there and
\(|r'\sin\theta|\le BT\delta\). Also \(|y'|\le (1+B)T\).
Elsewhere on the circle \(y\le -(1-\cos\delta)T\).
Thus a strip of depth \(\kappa D\) with
\(\kappa=(1-\cos\delta)/4\) meets only this graph.
Each vertical section in the strip is empty or runs from the
lower edge up to the graph, since there is at most one boundary
point in the open strip on any vertical line and \(U\) lies below
the graph locally. Clip the graph at the lower edge and extend
by that constant to an interval of length \(D\) containing the
horizontal projection of \(U\). Theorem~\ref{thm:cap} applies
after translation, with Lipschitz constant \(2(1+B)\).
\end{proof}

The same estimates allow some holes. As in the removal argument of
Jiang and Lin \cite[proof of Theorem~3.1]{JL}, one can credit the
modes supported in the removed region. If \(V,W\subset U\) are
disjoint open sets, zero extension and min--max give
\(N_V(k^2)+N_W(k^2)\le N_U(k^2)\). Hence if \(N_V(k^2)>0\)
and \(\Delta_k(U)\ge ckD\), then
\[
 \Delta_k(V)\ge c kD-
       \big(k^2|U\setminus V|-4\pi N_W(k^2)\big).
\]
Thus \(V\) satisfies the Dirichlet inequality at this frequency
if the expression in parentheses is at most \(ckD\), and the
inequality is strict if it is smaller. Here \(D=\operatorname{diam}U\). One can take \(W=\operatorname{int}(U\setminus V)\),
with count zero if it is empty.

\subsection{Two sharp asymptotic bounds for thin domains}

At large diameters, the slab argument also gives explicit constants.
In this paragraph \(r\) denotes the inradius at frequency one. Set
\[
 \beta_*=\min_{1\le t\le2}\left(\pi t-4\sqrt{1-t^{-2}}\right).
\]
This is the constant in Blanchi's stretching theorem
\cite[Theorem~1]{Blanchi}. His Theorem~2 and (5)--(6) already give
the transverse profile estimate for stretches of a fixed admissible
domain. Here the convex shape may vary along the sequence.
For related asymptotics in the regime of bounded scaled inradius
see Frank and Larson \cite[Theorem~1.8]{FL}.

\begin{proposition}\label{prop:thin}
Let bounded convex domains of diameter \(R\to\infty\) have
\(N_U(1)>0\). If \(r\) stays bounded, then
\(\liminf\Delta(U)/R\ge\beta_*\). If \(r\to\infty\) and
\(r=o(\sqrt R)\), then \(\liminf\Delta(U)/R\ge2\).
Both constants are sharp.
\end{proposition}

\begin{proof}
In the notation of the convex proof, \(2r\le H\le6r\).
Indeed one end of a vertical chord of length \(H\) has distance
at least \(H/2\) from the diameter line. The triangle formed with
the two ends of the diameter has area at least \(RH/4\), perimeter
at most \(3R\) and interior contained in \(U\).
Take \(L=\sqrt R\) in \eqref{eq:convex-slabs}, using \(H\) in place
of \(H_0\) in the estimates for total variation and height. Then
\[
 \Delta(U)\ge\sum_i\ell_i G(w_i)-O(H\sqrt R),\qquad G(w)=4d(w).
\]
We recall why \(G(w)\ge\beta_*\) for \(w\ge\pi\) and \(G(w)\to2\)
as \(w\to\infty\), cf.\ Blanchi \cite[(6) and Lemma~5]{Blanchi}.
Write \(t=w/\pi\), \(n=\lfloor t\rfloor\), \(q=t-n\) and
\(h(x)=\sqrt{1-x^2}\) on \([0,1]\). Then
\[
 \frac{G(\pi t)}4
 =\int_0^t h(x/t)\,dx-\sum_{j=1}^n h(j/t)
 =\int_0^1\{tx\}(-h'(x))\,dx ,
\]
where braces denote fractional part. The last equality follows by
integrating on each unit interval and the final fraction.
The integral tends to \(1/2\) by approximating \(-h'\) in \(L^1\)
by step functions.

For \(t\ge4\) use the trapezoid bound for the concave integrand
on \([0,n]\). On \([n,t]\), if \(q>0\), we have
\(h(x/t)\ge h(n/t)\sqrt{(t-x)/q}\). Hence
\[
 \frac{G(\pi t)}4\ge\frac12-
 \left(\frac12-\frac{2q}3\right)_+\sqrt{2q/t}
 \ge\frac12-\frac1{3\sqrt{2t}} .
\]
The loss is largest at \(q=1/4\). Using \(\sqrt2>140/99\) and
\(\pi<22/7\) gives
\(2-4/(3\sqrt8)>107/70>5\pi/4-12/5\ge\beta_*\) by testing \(t=5/4\).

For \(n=2,3\) the derivative \(j^2/(t^3h(j/t))\) of \(h(j/t)\)
decreases for \(t>j\), so \(G(\pi t)\) is convex on \([n,n+1]\).
Put \(a=n+3/10\) and \(h_j=h(j/a)\).

By squaring, the entries of \((.901,.494)\) and \((.953,.796,.417)\), respectively, exceed
the corresponding \(h_j\) by less than \(.001\). Substitution gives
\[
 3<B:=4\sum_{j=1}^n\frac{j^2}{a^3h_j}<3.1 .
\]
The tangent at \(a\) has slope \(\pi-B>0\). Its value at \(n\) is
\(n\pi-4\sum h_j+3B/10>8/5\), using \(\pi>3.14\).
For \(1\le t\le2\) the bound is the definition of \(\beta_*\).

Suppose first that \(H\) stays bounded. Write \(w=f-g\).
The step function with values \(w_i\) dominates \(w\) with
\(L^1\) error at most \(4H\sqrt R\). Uniform continuity of \(G\)
on the common bounded range gives
\(\sum_i\ell_i G(w_i)=\int_0^R G(w(x))\,dx+o(R)\).
Indeed the two widths differ by more than any fixed positive
amount on a set of length \(o(R)\). The set \(w\ge\pi\) is a
nonempty interval by concavity and vertical Poincar\'e. On each
remaining end interval \(G(w)=w\) has mean at least \(\pi/2\),
by comparison with the chord. This exceeds \(\beta_*\), as one
sees by taking \(t=5/4\). This proves the first bound.

If \(H\to\infty\) and \(H=o(\sqrt R)\), the error is still \(o(R)\).
For fixed \(0<\eta<1/2\) the slabs meeting
\([\eta R,(1-\eta)R]\) have \(w_i\ge\eta H\) by concavity.
There \(G(w_i)\) tends uniformly to two. Elsewhere it is
nonnegative. Let \(\eta\downarrow0\) to obtain the second bound.

For a rectangle of length \(A\to\infty\) and width \(w=o(\sqrt A)\),
separation of variables gives
\(\Delta=A G(w)+O(w)\) by discarding the fractional parts of
at most \(w/\pi\) longitudinal counts. Take \(w=\pi t_*\) for a
minimizer \(t_*\in(1,2)\) in the first case, and \(w\to\infty\)
in the second.
\end{proof}

\section{Concluding remarks}

Proposition~\ref{prop:thin} gives a sharp constant for long, thin
domains. What happens without a width restriction?
Does every sequence of convex domains \(U_j\) and frequencies \(k_j\)
with positive count and \(k_j D_j\to\infty\) satisfy
\[
            \liminf_j\frac{\Delta_{k_j}(U_j)}{k_jD_j}\ge\beta_*,
             \qquad D_j=\operatorname{diam} U_j\,?
\]
The universal estimate in \cite[(1)]{Blanchi} involves area divided by maximum
transverse width. For a long triangle this can be asymptotic to
half the diameter. The question also allows the initial shape to vary.
The proposition reduces the question to sequences whose inradii
at unit frequency are bounded below by a positive multiple of
\(\sqrt{k_jD_j}\), after passage to a subsequence.
In that remaining regime, does the lower bound rise to two?
The large-scale restriction matters. At the first eigenfrequency \(k\)
of the unit disk the trial function \(1-|x|^2\) gives \(k^2\le6\),
so the ratio is at most \(\pi/\sqrt6<\beta_*\).
For the last comparison use the tangent line at \(t=5/4\)
to the convex function defining \(\beta_*\). Its value at \(2\) is
\(2\pi-124/25\), and its slope is negative.

For Theorem~\ref{thm:cap}, keep absolute continuity but replace the
slope tail bound by a common modulus of continuity and bounded
total variation of the normalized profiles \(F(t)=f(Dt)/D\).
Does the conclusion survive, with a constant depending only on
these bounds and \(\kappa\)?

Here is the difficulty even with a common H\"older bound of exponent
\(1/2\). Take \(D=1\), \(\kappa=1/8\) and \(F=0\) on
\([3/8,5/8]\), with \(F=-1/8\) outside \([1/4,3/4]\) and linear
interpolation between. For \(n\ge8\) divisible by eight, divide the
plateau into cells of length \(1/n\). Cut a triangular notch of depth
\(1/n\) and base \(2/n^2\) at the center of each cell. The increment
of the perturbation over distance \(t\) is at most
\(\min(nt,1/n)\le\sqrt t\). The notches carry variation \(1/2\)
on intervals of total length \(1/(2n)\). This variation cannot
be discarded by the estimate in Section~\ref{sec:cap}.
These profiles are realized by taking the part of the disk of
radius \(1/2\) centered at \((1/2,-3/8)\) above its horizontal
diameter and below the modified graph. The disk contains
\([1/4,3/4]\times[-1/8,0]\), and the diameter remains in the closure.

\section*{AI statement}
OpenAI's GPT-6.3 Astra, Anthropic's Claude Fable~5.2
and Google's Gemini Carbon assisted with the proofs, exposition, revision
and review. The author takes full responsibility for all mathematical
results and the contents of this manuscript.

\end{document}